\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.6cm]{geometry}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Dval}{6.92}
\newcommand{\Dnum}{6.9173}

\title{A certified upper bound for the distortion of the trefoil knot}
\author{David Niedbala Giraudin\thanks{ORCID 0009-0009-1526-1178. Technical assistance: Claude (Anthropic).}}
\date{31 October 2026; this version 1 November 2026}

\begin{document}
\maketitle

\begin{abstract}
The distortion of a rectifiable closed curve $\gamma\subset\mathbb R^3$ is the supremum, over pairs of
distinct points, of the ratio of the length of the shorter arc of $\gamma$ between them to their
distance; the distortion $\delta(K)$ of a knot type $K$ is the infimum over all curves of type $K$.
For the trefoil, the published lower bound is $\delta\ge5\pi/3$, valid for every non-trivial knot
(a recent preprint claims $\delta>6.5321$), and the only upper bound we found in the literature is the
value $7.16$ obtained by numerical simulation. We exhibit
an explicit polygon with $192$ vertices, of knot type trefoil, whose distortion is at most $\Dval$.
The proof is computer-assisted: the knot type is certified by an explicit piecewise-linear path of
embedded polygons starting from a polygon on a torus, and the distortion by exact rational
arithmetic on every pair of edges. Two separately written verifiers are supplied.
\end{abstract}

\section{Introduction}

For a rectifiable closed curve $\gamma$ let $d_\gamma(p,q)$ be the length of the shorter of the two
arcs of $\gamma$ joining $p$ and $q$, and
\[
\delta(\gamma)=\sup_{p\ne q\in\gamma}\frac{d_\gamma(p,q)}{|p-q|},\qquad \delta(K)=\inf\{\delta(\gamma):\gamma\text{ of knot type }K\}.
\]
Gromov \cite{Gro78,Gro} showed $\delta(\gamma)\ge\pi/2$, with equality only for the round circle, and asked
whether $\delta(K)$ is bounded over all knots; Pardon \cite{Par} proved that it is not. Denne and
Sullivan \cite{DS} proved $\delta(K)\ge5\pi/3$ for every non-trivial tame knot; a recent
computer-assisted preprint \cite{Sch} claims $\delta(K)>6.5321$. For the trefoil, Denne and Sullivan mention that
numerical simulations \cite{Mul} produced a trefoil with distortion less than $7.16$; to our knowledge
this is the only upper bound recorded, and it is not accompanied by a certificate.

\begin{theorem}\label{thm:main}
There is a closed polygon $F$ with $192$ vertices, of knot type trefoil, with $\delta(F)\le\Dval$.
Consequently $5\pi/3\le\delta(\text{trefoil})\le\Dval$ (and $6.5321<\delta(\text{trefoil})$ if the
bound of \cite{Sch} is confirmed).
\end{theorem}

Since $\delta$ is invariant under all isometries of $\mathbb R^3$, reflections included, the bound
holds for both the left- and the right-handed trefoil. The numerical value of $\delta(F)$ is about $\Dnum$;
we do not claim that $F$ is close to optimal.

\section{Knot type}\label{sec:type}

\paragraph{The starting polygon.} Let $\Sigma$ be the polyhedral torus with vertices
$V(a,b)=\big((R+r c_b)c_a,\,(R+r c_b)s_a,\,r s_b\big)$, $a,b\in\mathbb Z/4$, where
$(c_k,s_k)=(\cos\frac{k\pi}{2},\sin\frac{k\pi}{2})$, $R=8$, $r=5$. Since $R>r>0$, its faces
$V(a,b)V(a+1,b)V(a+1,b+1)V(a,b+1)$ are planar convex trapezoids and $\Sigma$ is an embedded torus
bounding an unknotted solid torus. On the chart $(\alpha,\beta)\in(\mathbb R/\mathbb Z)^2$ of $\Sigma$
(bilinear on each face, mapping the boundary of each grid square homeomorphically onto the boundary of
the face) consider the line $t\mapsto(2t,3t)$. It meets the grid corners only at $t\in\frac14\mathbb Z$,
at four distinct corners. Cutting it at the grid lines $\alpha,\beta\in\frac14\mathbb Z$ gives points on
the boundaries of the faces; consecutive cut points lie on the boundary of a common face, and $P_0$ is
formed by the straight segments joining them. Distinct passes of the line through a grid square are
parallel chords, whose endpoints do not interleave on the boundary of the square, hence not on the
boundary of the face; two straight chords of a convex polygon with non-interleaving endpoints are
disjoint. So $P_0$ is a simple closed curve on $\Sigma$, isotopic on $\Sigma$ (face by face) to the
image of the line, a curve of class $(2,3)$, hence a trefoil \cite[\S3.C]{Rolfsen}. Each of its $16$
edges is subdivided into $6$ equal parts; the $96$ vertices are rational and become integers in the
unit $1/U$, $U=36\cdot2^{14}$.

\begin{lemma}[linear steps]\label{lem:step}
Let $C,C'$ be polygons with the same number of vertices, $\delta_0\ge\max_v|C'_v-C_v|$, and for each
$s\in[0,1]$ let $C_s=(1-s)C+sC'$. Suppose (i) every two non-adjacent edges of $C$ are at distance
$>2\delta_0$, and (ii) at each vertex, with adjacent edges $e_0,e$ and turning angle $\theta$,
$2\delta_0<\min(|e_0|,|e|)\cos(\theta/2)$. Then every $C_s$ is an embedded polygon, and $C$ and $C'$ have
the same knot type.
\end{lemma}

\begin{proof}
Points of an edge move by at most $\delta_0$, so non-adjacent edges of $C_s$ stay at positive distance.
An edge vector moves by at most $2\delta_0<|e|$, so its direction turns by
at most $\arcsin(2\delta_0/|e|)$, and by (ii) the turning angle between adjacent edges stays below
$\theta+2\arcsin(\cos(\theta/2))=\pi$; adjacent edges meet only at their common vertex. So every $C_s$ is
embedded. By compactness there is $\eta>0$ such that, for all $s$, non-adjacent edges of $C_s$ are at
distance $>\eta$, edges are longer than $\eta$ and turning angles are below $\pi-\eta$. Cut $[0,1]$ into
intervals on which every vertex moves by less than $\varepsilon$, and on each of them move the vertices
one at a time. For $\varepsilon$ small in terms of $\eta$, the two triangles swept by one such move meet
the polygon only along the two edges being moved, so each move is an elementary ($\Delta$-) move;
hence $C$ and $C'$ are equivalent \cite[Ch.~1]{BZ}.
\end{proof}

\paragraph{The path.} The certificate lists integer polygons $X_0=P_0,X_1,\dots,X_{75}$ (unit $1/U$);
then every edge of $X_{75}$ is split at its midpoint, which leaves the polygon unchanged and is exact in
the unit $1/(2U)$, and $44$ further polygons follow, the last being $F$. Each step $A\to B$ is
subdivided by the integer points $A+\lfloor j(B-A)/m\rfloor$, and every sub-step satisfies
Lemma~\ref{lem:step}. In verifier (i) both conditions are checked exactly, in integers. Write $D$ for
the largest squared displacement of a vertex (so $\delta_0^2=D$), $d_U=\lfloor\sqrt D\rfloor+1>\delta_0$
and $\ell_i=\lfloor\sqrt{|e_i|^2}\rfloor+1>|e_i|$. Condition (i) follows from
$\mathrm{dist}(e_i,e_j)\ge|m_i-m_j|-\frac12(|e_i|+|e_j|)$ ($m$ the midpoints) when
$4|m_i-m_j|^2>(4d_U+\ell_i+\ell_j)^2$, and otherwise from the exact rational distance between the two
segments; pairs whose midpoints are farther apart are excluded by an exact integer grid. For (ii), with
$n_0=|e_0|^2$, $n=|e|^2$, $m=\min(n_0,n)$ and $P=\lfloor\sqrt{n_0n}\rfloor$, the condition
$4\delta_0^2<m(1+\cos\theta)/2$ is implied by the integer inequality $8D(P+1)<m(P+e_0\cdot e)$.
Coordinates are asserted to be below $2^{24}$. Hence $F$ is a trefoil.

\section{Distortion of a polygon}\label{sec:dist}

Let $F$ have vertices $v_0,\dots,v_{n-1}$ and edges $e_i=[v_i,v_{i+1}]$ (indices mod $n$). Every pair of
distinct points lies on a pair of edges, so $\delta(F)=\max_{i\le j}\delta_{ij}$, where $\delta_{ij}$ is
the supremum of the ratio over $p\in e_i$, $q\in e_j$, $p\ne q$. For $i=j$ the ratio is at most $1$.

\begin{lemma}\label{lem:adj}
If $e_i$ and $e_j$ share the vertex $V$ and make the angle $\varphi\in(0,\pi]$ at $V$, then
$\delta_{ij}\le1/\sin(\varphi/2)$.
\end{lemma}

\begin{proof}
For points at distances $x,y\ge0$ from $V$, not both zero, the arc through $V$ has length $x+y$, so
$d_F(p,q)\le x+y$, and $|p-q|^2=x^2+y^2-2xy\cos\varphi$. Now
$2(x^2+y^2-2xy\cos\varphi)-(x+y)^2(1-\cos\varphi)=(x-y)^2(1+\cos\varphi)\ge0$, so
$(x+y)^2/|p-q|^2\le2/(1-\cos\varphi)=1/\sin^2(\varphi/2)$.
\end{proof}

With integer vectors $u=v'-V$, $w=v''-V$ along the two edges, $1/\sin(\varphi/2)\le D$ is equivalent
to $(D^2-2)|u||w|\ge D^2\,u\cdot w$, which holds if $u\cdot w\le0$ and is otherwise checked in squared
form with exact integers.

\begin{lemma}\label{lem:box}
Let $e_i,e_j$ be non-adjacent, $p(s)=v_i+s(v_{i+1}-v_i)$, $q(t)=v_j+t(v_{j+1}-v_j)$, and let
$[s_0,s_1]\times[t_0,t_1]\subset[0,1]^2$. Let $\ell_k^+\ge|e_k|$ be upper bounds. Then for $(s,t)$ in the
box, $d_F(p(s),q(t))\le\min(a_1,a_2)$ with
\[
a_1=(1-s_0)\ell_i^++\sum_{i<k<j}\ell_k^++t_1\ell_j^+,\qquad
a_2=s_1\ell_i^++\sum_{k\notin[i,j]}\ell_k^++(1-t_0)\ell_j^+,
\]
and $|p(s)-q(t)|\ge\mathrm{dist}\big([p(s_0),p(s_1)],[q(t_0),q(t_1)]\big)$.
\end{lemma}

\begin{proof}
The two arcs between $p(s)$ and $q(t)$ have lengths $(1-s)|e_i|+\sum_{i<k<j}|e_k|+t|e_j|$ and
$s|e_i|+\sum_{k\notin[i,j]}|e_k|+(1-t)|e_j|$, bounded by $a_1$ and $a_2$ on the box. The points $p(s)$,
$q(t)$ lie on the two sub-segments.
\end{proof}

For each non-adjacent pair the verifier starts from the box $[0,1]^2$ and accepts a box when
$D^2\,\mathrm{dist}^2\ge\min(a_1,a_2)^2$, splitting it into four otherwise. The sub-segment endpoints are
rational, the squared distance between two segments is computed exactly as the minimum over the
candidate points of the convex quadratic (interior critical point and the four sides of the parameter
square), and $\ell_k^+=\lceil 2^{20}|e_k|\rceil/2^{20}$ is computed with integer square roots. All
comparisons are exact.

\section{The certificate and its verification}

\paragraph{Result.} The path has $75+44$ steps and $249+44$ certified sub-steps; $F$ has $192$ vertices.
All $18\,336$ pairs of edges of $F$ satisfy the bound $\Dval$ ($806\,580$ boxes, maximal depth $7$).

\paragraph{Verification.} The certificate is the set of files \texttt{anc/DIST\_trefoil\_*.csv}: exact
integer coordinates, one file per array, the first line giving its shape. (i)
\texttt{anc/verify\_dist.py}, with \texttt{certlib.py}, \texttt{cert\_dist.py} and \texttt{p0.py}
(Python~3 with numpy): every test is an exact integer or rational test, as described above; floating
point only chooses how finely a step is subdivided. It runs in about two minutes. (ii) \texttt{anc/verify2\_dist.py} (numpy, scipy, python-flint), written separately
except for the definition of $P_0$ (\texttt{p0.py}), which both share: for the path, a
KD-tree candidate search with double precision, explicit margins and exact rational distances for close
pairs; for the distortion, Arb balls \cite{Arb} and, on each box, the Lipschitz bound
$|p(s)-q(t)|\ge|p(s_c)-q(t_c)|-h_s|e_i|-h_t|e_j|$ about the centre of the box instead of the exact
sub-segment distance. Both accept the certificate with the bound $\Dval$. The two programs implement the same reductions,
Lemmas~\ref{lem:step}, \ref{lem:adj} and~\ref{lem:box}, so their agreement guards against programming
errors, not against an error in these lemmas. Both reject the bound $6.94$
for the $96$-vertex polygon $X_{75}$, whose distortion is about $6.9441$; the path checks reject a
path in which one vertex of one intermediate state is moved onto another strand, and a path ending
at the reflection of $X_{75}$ in a plane, which is the other trefoil. When a claimed bound is wrong by a very small amount, the exact
verifier may need a long time before rejecting it; it never accepts it.

\end{document}